\documentclass[10pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=161mm,textheight=256mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}

\newcommand{\rk}{\operatorname{rank}}

\definecolor{sea}{HTML}{13536F}
\definecolor{rust}{HTML}{9D421C}
\definecolor{pale}{HTML}{E4EFF0}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\renewcommand{\arraystretch}{1.1}

\newcommand{\im}{\operatorname{im}}

\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Spec}{\operatorname{Spec}}

\newcommand{\Fq}{\mathbb F_q}
\newcommand{\fru}{\mathfrak u}

\newcommand{\cC}{\mathcal C}
\newcommand{\Aut}{\operatorname{Aut}}
\hypersetup{pdftitle={The asymptotic class number of the unitriangular group},pdfauthor={Eren Ercan}}
\title[The unitriangular class number]{The asymptotic class number of the unitriangular group}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{30 December 2026}
\begin{document}
\begin{abstract}
We prove Lim's conjecture on the number $k_n(q)$ of conjugacy classes of the upper unitriangular group. For fixed $n$ and $q$ tending to infinity through prime powers we obtain $k_n(q)=K_n q^{\nu_n}+O_n(q^{\nu_n-1})$, where $\nu_n=\lfloor n(n+6)/12\rfloor$ and $K_n=n/\gcd(n,6)$ except for $K_7=8$. Over every algebraically closed field the commuting variety of strictly triangular matrices has dimension $\binom n2+\nu_n$. Its largest components are rational and we classify them by the parabolic nilradicals onto which they project. We use the reduction of Nilradical at the image of the square. Retaining the scalars on matched columns and the vectors on isolated columns gives the sharp exponent. For a uniform commuting pair, the component also determines the joint limiting ranks of any fixed number of nonzero homogeneous binary forms in the two matrices.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents\par
\medskip\noindent\begin{minipage}{\linewidth}
\small\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.26\linewidth}>{\raggedright\arraybackslash}Xr@{}}
\toprule \textbf{Hypotheses} & \textbf{Conclusion} & \textbf{Proof}\\\midrule
Any prime power $q$ & $q^{\nu_n}\le k_n(q)\le8^n n!\,q^{\nu_n}$ with $\nu_n=\lfloor n(n+6)/12\rfloor$. & \S\ref{opt}\\
Algebraically closed field & The largest commuting components have dimension $\binom n2+\nu_n$ and are rational over the prime field. & \S\S\ref{top}--\ref{classification}\\
Fixed $n$, $q\to\infty$ & The leading coefficient is $n/\gcd(n,6)$ except at $n=7$, where it is $8$. & \S\ref{classification}\\
\bottomrule
\end{tabularx}
\end{minipage}\par\medskip

\section{The degree over large fields}
Write $U_n(q)$ for the upper unitriangular group over $\Fq$ and $k_n(q)$ for its class number. Put
\[
 N_n=\binom n2,\qquad \nu_n=\left\lfloor\frac{n(n+6)}{12}\right\rfloor .
\]
\begin{maintheorem}\label{sharp}
For every $n\ge1$ and every prime power $q$,
\[
                   \boxed{q^{\nu_n}\ \le\ k_n(q)\ \le\ 8^n n!\,q^{\nu_n}.}
\]
Consequently a polynomial giving the count on any unbounded set of field orders has degree $\nu_n$. A rational function agreeing on such a set has numerator degree minus denominator degree $\nu_n$.
\end{maintheorem}

Let $\fru_n$ be the strictly upper triangular matrices. Regard
$\cC_n=\{(X,Y)\in\fru_n^2:XY=YX\}$ as a variety.
\begin{maintheorem}\label{geo}
Over every algebraically closed field, $\dim\cC_n=N_n+\nu_n$. Every component of this dimension is rational and defined over the prime field. Write $b_n(p)$ for their number in characteristic $p$, allowing $p=0$. There is a formula for $b_n(p)$ in Section~\ref{top}. For all prime powers of characteristic $p$,
\[
                  k_n(q)=b_n(p)q^{\nu_n}+O_n(q^{\nu_n-1}).
\]
For fixed $n$ the coefficient is $b_n(0)$ outside finitely many characteristics.
\end{maintheorem}

Higman \cite{H} found the leading quadratic lower exponent. Vera-L\'opez and Arregi \cite{VA} obtained the lower bound in Theorem~\ref{sharp}. Pak and Soffer \cite[Section 7.4]{PS} discuss the degree prediction. Lim \cite{L,L2}, in particular \cite[Proposition~1.4 and Conjecture~1.5]{L3}, predicts the equivalent $K_n q^{\nu_n}$ and proves the lower bound $K_n(q-1)^{\nu_n}$, where $K_7=8$ and $K_n=n/\gcd(n,6)$ otherwise. We prove $b_n(p)=K_n$ in Theorem~\ref{lim}. Section~\ref{leading} bounds the possible flags and Section~\ref{classification} constructs the components directly. The construction is independent of the set partition count.

The December 2026 research draft of Nilradical \cite{Ni} proves failure of polynomiality at size forty, an interpolation theorem and the sharp growth constant $1/12$ as the size tends to infinity. Theorem 1 there bounds the exponent for fixed size from above by $\lfloor n^2/12\rfloor+n$. We use its proof in Sections 3--5, including the choice of subspace, the generation condition, the filtration of the isolated columns and the quadratic inequality. We give the details needed to retain the linear term. In particular our proof of Theorem~\ref{sharp} is independent of the counterexample calculation in \cite{Ni}.

\begin{corollary}
At most $306$ nonnegative sizes admit rational formulas in characteristic zero valid for all sufficiently large field orders.
\end{corollary}
\begin{proof}
Apply the interpolation proof of \cite[Section 8]{Ni} at size $40$ with degree bound $\nu_{40}=153$. The general interpolation statement there needs only an upper bound of order $q^d$ and $2d+1$ sizes. With $d=153$ any $307$ such sizes contradict the counterexample at forty. We detail the argument below.
\end{proof}

\section{Counting with diagonal entries fixed}
On a coordinate space $V$ with its ordered basis write $U(V)=1+\fru(V)$. Its flag consists of the initial coordinate spaces. Conjugation on $\fru(V)$ counts the same orbits as on $U(V)$. The following table gives the exponents in the upper bound. We define the parameters in the proof.
\[
\begin{array}{ll}
\toprule
\text{Choices after fixing the discrete data}&\text{exponent}\\
\midrule
\text{nonzero arrow coefficients}&r\\
\text{operators on } W \text{ weighted by inverse centralizer}&(t-C)/2\\
\text{stabilizer remaining on } W &d\\
\text{columns on arrows modulo shears}&r(a+u)\\
\text{isolated columns with }p\text{ increases at the end}&u(c-p)+ap-\binom{p}{2}\\
\bottomrule
\end{array}
\]
The last line retains the coefficient of each new vector. Its linear contribution is $p/2\le c/2$. With the arrow coefficients and the term $t/2$ this costs at most $(2r+c+t)/2=n/2$.

\subsection{The image of the square}
Fix $X\in\fru(V)$ and let $W=X^2V$, $t=\dim W$. In each Schubert cell a unitriangular matrix moves $W$ to the coordinate representative by column elimination. Write $Q$ for the remaining coordinates with their original order. With $W$ displayed first we have
\[
 X=\begin{pmatrix}A&R\\0&D\end{pmatrix},\quad
 D^2=0,\qquad W=A^2W+\im(AR+RD).
\]
For $j\in Q$ write $H_j$ for the span of the coordinates of $W$ preceding $j$. Thus $R$ belongs to
$H=\{S:Q\to W\mid S_j\in H_j\}$, using subscripts for columns.

A change of basis in $U(Q)$ reduces $D$ to a matching of $r$ arrows $J\to I$ with $I<J$ and nonzero coefficients $\lambda$, and $c$ isolated positions. Indeed take the first nonzero column $J$ and its last nonzero entry $\lambda$ in row $I$. Replace $e_I$ by $\lambda^{-1}De_J$, then clear row $I$ in later columns by additions of $e_J$. The new column $I$ is zero and $D^2=0$ forces row $J$ to vanish. Continue on the remaining positions. The pattern and coefficients are unique. For the pattern use the ranks of the submatrices on rows $\ge i$ and columns $\le j$. With the same pattern, the $(I,J)$ equation in $gD=D'g$ reads $\lambda=\lambda'$ for $g\in U(Q)$. There are at most $(n-t)!$ patterns since each gives an involution.

Fix one representative $A$ per $U(W)$-orbit. A shear from $Q$ to $W$ changes $R$ by an element of $\delta H$, where
$\delta S=AS-SD$. This endomorphism splits over the arrows and isolated positions. Put
\[
 a=\dim\ker A,\qquad u=\dim(\ker A\cap AW),\qquad v=a-u .
\]
On an arrow its kernel satisfies $AS_J=\lambda S_I$, $AS_I=0$. The kernel and cokernel have the same dimension, at most $\dim\ker A^2=a+u$. Equality holds precisely when $\ker A^2\subset H_J$ and $\ker A\cap AW\subset H_I$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.04cm,y=0.82cm,>=Latex, every node/.style={font=\small}]
\draw[sea,thick] (0,0)--(12,0);
\foreach \x/\lab in {0/1,2/2,5/3,6/4,10/5,12/6}{
\fill[sea] (\x,0) circle(2.5pt);
\node[sea,above] at (\x,0.05) {$w_{\lab}$};}
\foreach \x/\lab in {1/I,4/z_1,7/J,9/z_2,11/z_3}{
\draw[rust,fill=white,thick] (\x,0) circle(2.7pt);
\node[rust,below] at (\x,-0.06) {$\lab$};}
\draw[->,rust,thick] (7,0.16) to[out=130,in=50] node[above] {$\lambda$} (1,0.16);
\foreach \x/\lab in {4/1,9/2,11/3}{\draw[->,gray] (\x,-0.6)--(\x,-1.14);
\node at (\x,-1.46) {$V_{\lab}$};}
\draw[->] (4.38,-1.46)--(8.62,-1.46);
\draw[->] (9.38,-1.46)--(10.62,-1.46);
\draw[->] (11.38,-1.46)--(12.42,-1.46);
\node[right] at (12.42,-1.46) {$W/AW$};
\end{tikzpicture}
\caption{The original order determines the available columns. At $z_1$ only $w_1,w_2$ are available. A vector chosen there can disappear in a later quotient. The count records when a new vector survives in $W/AW$.}\label{fig}
\end{figure}

\subsection{Isolated columns}
List the isolated positions $z_1<\cdots<z_c$. After the shears, an isolated column belongs to $V_i=H_{z_i}/AH_{z_i}$. We have maps
\[
        V_1\longrightarrow\cdots\longrightarrow V_c\longrightarrow T=W/AW .
\]
They satisfy $\dim V_i\le a$ and $\dim\ker(V_i\to T)\le u$. For the latter use
$(H_{z_i}\cap AW)/AH_{z_i}$ and apply rank-nullity to $A$ on $H_{z_i}\cap AW$.
The subgroup $U_c$ on these positions commutes with $D$ and fixes the arrows. Given representatives of the preceding columns, let $S_i\subset V_i$ be the span of their images. One can choose the current column modulo $S_i$ by adding preceding columns. Recursively choosing one lift per vector in $V_i/S_i$ therefore suffices to cover all orbits.

If the previous columns span dimension $h$ in $T$, the choices increasing this dimension cost at most $q^{a-h}$. The choices keeping the dimension fixed cost at most $q^u$ by the kernel bound. For a given set of $p$ increases this gives at most
\begin{equation}\label{isolated}
             q^{u(c-p)+ap-\binom p2}
\end{equation}
possibilities. In particular no division by a diagonal torus is needed.

\subsection{The stabilizer and the flag}
The centralizer $C_A$ in $U(W)$ acts on the data just counted. For an arrow put $E_J=AR_J+\lambda R_I$. The $E_J$ generate $W$ as an $A$-module since they span modulo $AW$ by the image-of-the-square condition. In particular $r\ge a$. If $g\in C_A$ preserves a class after the isolated changes, its effect on the arrows is still a shear. Thus $(g-1)E_J=A^2 S_J$ for some $S_J$. It follows that
\[
    (g-1)W\subset A^2W,\qquad
    |\operatorname{Stab}|\le q^d,\qquad d=\dim\Hom_{\Fq[A]}(W,A^2W).
\]
So the number of orbits for this $A$ is at most the preceding count times $q^d/|C_A|$. Further changes on $Q$ can only decrease it.

Let $b_i$ be the column lengths of the Jordan diagram of $X$. Then $b_1=r+c,\ b_2=r,\ b_3=a,\ b_4=u$. The columns of $A$ are $b_3,b_4,\ldots$. Put
\[
 C=\sum_{j\ge3}b_j^2,\qquad d=\sum_{j\ge3} b_j b_{j+2}.
\]
These count homomorphisms into $W$ and $A^2W$, respectively, by summing minimum block lengths. Write $A_0$ for an abstract representative and $\mathcal F(A_0)$ for its invariant full flags. Counting identifications carrying a flag to the coordinate flag gives
\begin{equation}\label{mass}
  \sum_{[A]} |C_A|^{-1}
  =\frac{\#\{A\in\fru_t\text{ of this type}\}}{|U_t(q)|}
  =(q-1)^t\frac{\#\mathcal F(A_0)(\Fq)}{|\Aut_{\Fq[A_0]}(W)|}
  \le 4^t t!\, q^{(t-C)/2}.
\end{equation}
Here the sum includes all $U_t$-orbits of the type. Indeed $|\Aut|\ge 2^{-t}q^C$ by invertibility on the multiplicity spaces of equal blocks. For an invariant first line of height $j-1$ in the image filtration, the available lines lie in a space of dimension $b_{j+2}$. Quotient by that line decreases just $b_{j+2}$ by one. Thus $\#\mathcal F(A_0)(\Fq)\le 2^t t!\,q^{(C-t)/2}$ by induction.

\section{Optimization and the lower bound}\label{opt}
Set $s=\min(v,c)$, $F=uc+vs-s^2/2$ and
$G=r(a+u)+F+d-C/2$. We recall the numerical inequality of \cite[Lemma 5]{Ni} with the information needed for the leading term.

\begin{lemma}\label{num}
We have $G\le n^2/12$. For $0\le p\le c$ the integer
\begin{equation}\label{integer}
 E(p)=r+(t-C)/2+d+r(a+u)+u(c-p)+ap-\binom p2
\end{equation}
is at most $\nu_n$. If equality holds, all Jordan blocks of $X$ have length at most five, and either $p=c$ or $c=1$ and $v=0$.
\end{lemma}
\begin{proof}
Let $m_j=b_j-b_{j+1}$, so $m_1=c$ and $m_3=v$. Expanding gives
\[
 n^2/12-G=\sum_{i,j\ge1}K_{ij}m_i m_j+\tfrac12(c^2-(c-v)_+^2)
\]
with $2K_{ij}=ij/6-\min(i,(j-2)_+)-\min(j,(i-2)_+)+\min((i-2)_+,(j-2)_+)$. For $i\le j,\ j\ge6$, $12K_{ij}$ is $i(j-6)$ if $j\ge i+2$, $(i-2)(i-3)$ if $j=i+1$, and $(j-3)^2+3$ if $i=j$. The remaining sum including the correction, multiplied by $12$, is
\[
\begin{cases}
 (2c+m_2-m_4-2m_5)^2+3(m_2-m_4)^2+3(v-c-m_5)^2 & c\le v,\\
 (c+2m_2-2m_4-m_5)^2+3(v-m_5)^2+3m_5^2+6(c-v)v & c>v.
\end{cases}
\]
This proves the inequality. The gap from $n(n+6)/12$ to $E(p)$ is
\[
 (n^2/12-G)+(c-p)/2+(vs-s^2/2-vp+p^2/2).
\]
All terms are nonnegative and the fractional part of $n(n+6)/12$ is at most $7/12$. A block of length at least six costs at least one in the first term. If $p<c$ at equality then $p=c-1$. The last term must vanish, so $v=c-1$. The second sum of squares forces $v=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sharp}]
For fixed $t$, positions, matching, Jordan type on $W$ and set of increases on the isolated positions, \eqref{isolated} and \eqref{mass} give at most $4^t t!\,q^{E(p)}$ orbits, including the choices of arrow coefficients. There are $\binom nt$ positions, at most $(n-t)!$ matchings, at most $2^c$ choices of increases and at most as many Jordan types as compositions of $t$. Use $4^t 2^c\le4^n$ and sum the numbers of compositions over $0\le t\le n$, including the empty composition, to obtain $2^n$. This proves the upper bound.

For the lower bound use the four consecutive blocks of \cite[Section 3]{Ni}. If their lengths are $x,y,z,w$, vary the three immediately upper off-diagonal blocks freely, setting all other entries to zero. Conjugate choices in this family differ there by the actions of the four unitriangular diagonal blocks, as follows by block multiplication. Thus the exponent is at least $xy+yz+zw-N_x-N_y-N_z-N_w$. For $n=6j+r$ start at $(j,2j,2j,j)$ and add, in order for $0\le r<6$,
\[
 (0,0,0,0),\ (0,1,0,0),\ (0,1,1,0),\
 (1,1,1,0),\ (1,1,1,1),\ (1,2,1,1).
\]
Substitution gives $\nu_n$. Growth along an unbounded set of positive integers gives the assertions on degrees.
\end{proof}

For the interpolation corollary, \cite[Proposition 10 and the proof of Theorem 2]{Ni} proves the implication for any bound $k_n(q)\le Bq^d$. Modulo $(q-1)^{d+1}$, the number of commuting pairs as a function of the size is a sum of binomial polynomials through degree $2d$. One groups pairs by the subset of nonisolated indices. On $j$ such indices the diagonal action scales freely on a set of at least $\lceil j/2\rceil$ indices, by choosing one omitted vertex per connected component of the undirected support graph. Interpolation at $2d+1$ sizes and clearing denominators gives a polynomial congruence for a fixed multiple of $q^{N_n} k_n(q)$. Invert $q^{N_n}$ modulo $(q-1)^{d+1}$ and keep the remainder of degree at most $d$. Both sides are $O(q^d)$, giving equality for large $q$. Theorem 3 of \cite{Ni} excludes this at $n=40$.

\section{The components of largest dimension}\label{top}
Here is a formula using ordinary matrix ranks. The rationality assertion will follow from the identification in Section~\ref{classification}. It can be used in any characteristic. All Jordan blocks have size at most five. Use a field $k$ of the chosen characteristic and the following data.
\begin{enumerate}
\item Choose $t$, the positions for $W$, and an arrow matching on the complement. Take a Jordan type on $W$. Its columns after prefixing $r+c,r$ must form a partition of $n$. Retain only $E(c)=\nu_n$. This includes the exceptional case of Lemma~\ref{num}, since $E(0)=E(1)$ when $c=1,v=0$.
\item Choose a sequence of box removals down to the empty partition on $W$. Build a generic invariant flag of $A_0$ with those successive quotient types. At each step removing from column $j$ choose a generic line in $\ker A_0\cap A_0^{j-1}W$ of height $j-1$ for the current quotient operator, and pass to the quotient. In any adapted basis let the operator be $A$.
\item Give the arrows independent nonzero coefficients. Take $R$ generic in $H$. Discard if $AR+RD$ fails to span modulo $AW$. In the following rank test take dimensions over the field of rational functions in all the parameters. Let $Z$ be the kernel of
\[
 \begin{split}
 \fru(W)\oplus\fru(Q)\oplus H&\longrightarrow
        \fru(W)\oplus\fru(Q)\oplus H,\\
 (B,F,S)&\longmapsto ([B,A],[F,D],BR-RF-AS+SD).
 \end{split}
\]
Put $z_D=\dim\ker(\operatorname{ad}D|_{\fru(Q)})$. Count the datum once precisely when
\begin{equation}\label{test}
         \dim Z-z_D = r(a+u)+ac+d-N_c .
\end{equation}
\end{enumerate}
The number counted is $b_n(\operatorname{char} k)$. The choice of adapted basis preserves the position conditions. Generic lines can use ordinary affine charts, so all these tests are over purely transcendental extensions of the prime field.

\begin{proof}[Proof of Theorem~\ref{geo} and the formula]
The identity $\#\cC_n(\Fq)=q^{N_n}k_n(q)$ follows by summing centralizers. Apply Theorem~\ref{sharp} along all extensions of a fixed finite field and use the dimension consequence of Lang--Weil \cite{LW}. In characteristic zero use constancy of fibre dimension on an open part of $\Spec\mathbb Z$ for this finite type model.

For the finer assertions, stratify $X$ by the data above, including the successive types of $A$ in the flag, before imposing any generic test. In moving $W$ to its coordinate position one may use the canonical echelon section. On $Q$ the matching reduction is unique in pattern and coefficients. The stratum of $A$ for each sequence is geometrically irreducible and unirational. Indeed the successive choices of lines give open subsets in projective bundles, since the ranks are fixed. The tower has dimension $(C-t)/2$ by the successive column decreases. Ordered bases adapted to the resulting flag form a triangular group torsor, trivial on a dense open by elimination. Sending these bases to the corresponding $A$ has fibres the automorphism group of $A_0$. In \eqref{mass} each sequence separately contributes
\[
                q^{(t-C)/2}(1+O_n(q^{-1})).
\]
This follows as well by counting the lines at each step, whose leading coefficient is one. The data for $W$, for the matching including its orbit and coefficients, and for $R$ add irreducible unirational choices, subject to the open generation condition. The stratum can be empty. All constructions are defined over the prime field.

We justify carefully why a closed rank condition on $R$ cannot add a component at the top. The orbit estimate holds for every invariant restriction of the data. The specified sets of increases are used to count under the smaller group consisting of shears, $C_A$ and the isolated changes. If $c\ge2$, the part with $p<c$ contributes at most $O_n(q^{\nu_n-1})$ by Lemma~\ref{num}. The number of full orbits meeting this part is bounded by the same estimate. On $p=c$, $U_c$ acts freely on $H/\delta H$ because the terminal images are independent. For $c\le1$ the group is trivial and we can take the whole space. Thus in both cases one can count any invariant subfamily here by counting its $R$'s and dividing by $q^{\dim\delta H+N_c}$. Then use $q^d/|C_A|$ as before. A proper closed condition on the irreducible parameter space costs at least one power of $q$ by the dimension bound for points of a fixed variety. This also applies if the loss occurs on the flag, using the basis description of \eqref{mass}. The argument counts orbits of matrices $X$. Multiplication by $q^{N_n}$ counts the corresponding commuting pairs for any union of these orbits. The successive types and the generic rank conditions are invariant under the reduction group. Thus the lower-dimensional assertion holds geometrically by passing to field extensions.

For completeness the contribution from the dense open of constant rank can be computed without any orbit bound. After fixing $W$, divide the count by the order of its stabilizer in $U_n$, namely $q^{N_t+N_{n-t}+\dim H}$, and weight $X$ by the order $q^{\dim Z}$ of its centralizer. Indeed a centralizing matrix preserves $W=X^2V$, and subtracting the identity gives the indicated linear system. For fixed arrow coefficients the $D$-orbit has size $q^{N_{n-t}-z_D}$. The $R$ choices cancel $q^{\dim H}$ to leading order. With the flag contribution and $(q-1)^r$, the exponent in the class count is therefore
\[
                 r+(t-C)/2+\dim Z-z_D
\]
with leading coefficient one. This equals $\nu_n$ precisely in \eqref{test} for the retained data. The same count applies without generic restrictions when one subtracts the lower-dimensional loci just bounded. Rank on each generic chart and the generation test are constant outside finitely many characteristics, by clearing denominators in the minors. All errors are uniform for fixed $n$, by the bounded degrees and the finite number of charts (or by applying the argument first off the exceptional primes and then to each of them).

Above the open set of constant rank the commuting partners form a vector bundle. Its total space is unirational and geometrically irreducible. Distinct data have disjoint constructible strata, so their top-dimensional closures are distinct. The same reasoning applies in characteristic zero by spreading the finite collection of strata and rank conditions to all sufficiently large primes. This proves Theorem~\ref{geo} up to rationality.
\end{proof}

\section{An upper bound on the number of components}\label{leading}

We prove $b_n(p)\le K_n$ by bounding the number of data attaining \eqref{test}. In the next section we construct that many components explicitly. For $n\le7$ use the polynomials in \cite[Appendix A]{PS}. Henceforth $n\ge8$. Work at the generic point of a datum from Section~\ref{top} which contributes in top dimension. We may take the arrow coefficients to be one by diagonal conjugation. In this section denote the multiplicities of blocks of lengths $1,\ldots,5$ in $X$ by
\[
                 (c,h,v,w,z),\qquad r=h+a,\quad a=v+w+z,\quad u=w+z .
\]
The type of $A$ is $(3^z,2^w,1^v)$. A useful restriction from $E(c)=\nu_n$ is
\begin{equation}\label{small}
  (x+2y)^2+3x^2+3e^2\le7,\qquad x=h-w,\quad y=c-z,\quad e=v-c-z .
\end{equation}
Indeed the left side is $n(n+6)-12E(c)$ by expansion. Thus $x,y,e\in\{-1,0,1\}$. If $v>0$ then $c\le v$, since $v<c$ would require $z=0,\ e=-1,\ c=1$. If $v=0$ then $c+z\le1$, and $w>0$ for $n\ge8$.

\subsection{Lifting changes of the matching}
Use the following subspaces of $W$ and of $T=W/AW$, with quotient map $\pi$:
\[
 K=\ker A,\quad K_2=\ker A^2,\quad B=K\cap AW,\quad
 E=K+AW,\quad S=\pi K,\quad P=\pi K_2 .
\]
Here $B=AK_2$ has dimension $u$, and $S\subseteq P\subseteq T$ have dimensions $v,v+w,a$. Write $I_j,J_j$ for the target and source of arrow $j$, respectively. Put $V(j)=\pi H_{I_j}$ and $l_j=\pi R_{I_j}$. The vectors $l_j$ are independently generic in $V(j)$ and span $T$. We work with the original order on all the coordinates.

\begin{lemma}\label{lift}
For each arrow $B\subset H_{I_j}$ and $K_2\subset H_{J_j}$. At every isolated position $s$ one has $K\subset H_s$. For any strictly upper triangular $F$ commuting with $D$, one may change its isolated-to-isolated entries and find a strictly upper triangular $G$ on $W$ commuting with $A$, and columns $L_i\in H_i$, such that
\begin{equation}\label{liftEq}
             GR-RF=AL-LD .
\end{equation}
With $F=0$ every linear map $G:T\to A^2W$, composed with $\pi$, occurs. If $V(j)\ne0$ then $AW\subset H_{I_j}$ and $H_{J_j}=W$.
\end{lemma}
\begin{proof}
Equality is necessary in the arrow and isolated column bounds, giving the asserted inclusions by rank-nullity. Indeed for $c\ge2$ the terminal images of the isolated columns are independent by Lemma~\ref{num}, so their orbit dimension is $N_c$. For $c\le1$ this orbit dimension is zero. Now project the kernel in \eqref{test} to the centralizer of $D$ modulo the isolated changes. Its target dimension is $z_D-N_c$. In the kernel of this projection the only possible $F$ acts on isolated columns. The arrow equations imply $GW\subset A^2W$ by generation. Then the isolated equations modulo $AW$ force $F=0$ by independence when $c\ge2$. The remaining dimension is at most $d+\dim\ker\delta$. Equality in \eqref{test} requires surjectivity and all $d$ maps.

For such a map and a nonzero $l_j$, the equations are
\[
      GR_{I_j}=AL_{I_j},\qquad GR_{J_j}=AL_{J_j}-L_{I_j}.
\]
The second gives $L_{I_j}\in AW$, while the first ranges over $A^2W$. Hence $H_{I_j}$ contains $AW$ since it contains $B$. Adding the first equation to $A$ times the second gives $A^2 H_{J_j}=A^2W$, as required.
\end{proof}

\begin{lemma}\label{levels}
The arrows with any common value $V=V(j)$ form a group in the order of the coordinates of $Q$, ignoring isolated positions. Within a group all the targets occur first and the sources occur in reverse matching order. Distinct groups have strictly increasing $V$ and are separated, with every source of the earlier group before every target of the later one. There are at most two nonzero values of $V$, the last being $T$. If a zero group occurs, the first nonzero value contains $P$.
\end{lemma}
\begin{proof}
Whenever $I_i<J_j$, lift the elementary entry sending $J_j$ to $I_i$. On putting $E_k=AR_{J_k}+R_{I_k}$, equation \eqref{liftEq} gives
\begin{equation}\label{beta}
   GE_k\equiv \delta_{jk}AR_{I_i}\pmod{A^2W}.
\end{equation}
Thus $GW\subset AW$ by generation. In the $J_j$ column, reduction modulo $AW$ gives $l_i=\pi L_{I_j}$. Genericity implies $V(i)\subseteq V(j)$, proving separation.

If $I_i<I_j$ and $J_i<J_j$ in the group, lift the simultaneous entry sending $I_j$ to $I_i$ and $J_j$ to $J_i$. The induced map on $T$ sends $l_j$ to $l_i$ and the other $l$'s to zero. This contradicts strict triangularity on the induced flag when $V\ne0$, since $l_i$ is generic in the flag step $V$. For $V=0$ the induced map on $T$ vanishes. The $J_j$ column would then give $\pi R_{J_i}=0$ since $H_{I_j}\subset AW$. This is impossible as $H_{J_i}\supseteq K_2$ and $\dim P=v+w>0$ for $n\ge8$. The reversed order also forces all targets before all sources. After a nonzero group all target prefixes are $W$ by Lemma~\ref{lift}. After a zero group they contain $K_2$. The spanning condition gives the last value.
\end{proof}

For clarity we record the two independence tests used below. A vector in a spanning list is called essential here if omitting it decreases the span. In \eqref{beta} the induced map
$\beta:T\to AW/A^2W$ sends $l_j$ to the class of $A R_{I_i}$ and all the other $l_k$ to zero. It sends $S$ into the image of $B$ since $G$ commutes with $A$. Taking $i=j$ shows that
\begin{equation}\label{essential}
\begin{array}{ll}
 V(j)\not\subseteq S &\Longrightarrow\ l_j\text{ is essential in }T,\\
 V(j)\not\subseteq P &\Longrightarrow\ l_j\bmod S\text{ is essential in }T/S .
\end{array}
\end{equation}
Indeed $A$ induces $T\to AW/A^2W$ with kernel $S$ and inverse image of the image of $B$ equal to $P$. Also, if an earlier group has $V\not\subseteq S$, then every later vector is essential modulo $S$. Use the simultaneous entry in the preceding proof from a later arrow to an earlier one. Its induced map on $T$ preserves $S$ and has just the indicated nonzero value on the spanning list.

\subsection{The possible groups}
Suppose first $v>0$. An isolated position must precede every nonzero target. Indeed if it follows one, lift the entry sending that position to the target. Then $GW\subset A^2W$ by the arrow equations, so the target vector would be in the span of the preceding isolated images in $T$. These are fewer than $v$ generic vectors in spaces each containing $S$ and cannot contain the independently generic target vector in their span. To see the last assertion, specialize those preceding vectors into $S$ independently, avoiding the given vector. Likewise an isolated position must follow all zero sources. Otherwise lift the entry sending such a source to the isolated position. Equation \eqref{beta} with that column in place of $I_i$ gives $GW\subset AW$ and then $\pi R_s=0$, a contradiction.

If there is a proper nonzero group $V$ then $S\subseteq V$. For $z>0$ the full group is essential modulo $S$ by \eqref{essential}, so $S$ lies in the span of the earlier group. For $z=0$ and $V\not\subseteq S$ use the simultaneous-entry test after \eqref{essential} for the same conclusion. If $z=0$ and $V\subseteq S$, an isolated position forces $S\subseteq V$ by its prefix. With $c=0$ we have $v\le1$ in this case by \eqref{small}. A proper group must lie in $P$, since otherwise all nonzero arrows would be essential modulo $S$, impossible when $v>0$.

If $S\subsetneq V\subseteq P$, all nonzero arrows are essential in $T$. Thus there are $h$ zero arrows. If $h>0$ we get $V=P$ by Lemma~\ref{levels}. Otherwise $w\le1$ by \eqref{small}, again giving $V=P$.
In all cases the vectors belonging to the proper nonzero group span $V$. Indeed, whenever the full vectors are essential modulo $S$, the earlier span contains $S\ne0$ and is generated by independent generic choices in $V$. A generic proper subspace of $V$ cannot contain $S$. The outstanding case is $V=S$, $z=0$. If $c=0$, $v\le1$. Otherwise the first isolated column has prefix contained in $E=K$, so its image in $T$ is a generic vector of $S$. Lifting the entries from each full source to a fixed full target gives maps $\beta$ supported on each full vector in turn, with nonzero value. They kill that isolated image by \eqref{liftEq} since $AH_s=0$. The full vectors are essential, so the isolated image belongs to the earlier span. This proves the claim.

We can now list the possibilities when $v>0$. Write a pair $(V,b)$ for a group of $b$ arrows with that value, omitting groups of size zero.
\begin{equation}\label{two}
\begin{array}{c|ccc}
 \mathrm{I} & (S,h+v)&(T,u)&\\
 \mathrm{II}&(0,h)&(P,v+w)&(T,z)
\end{array}
\end{equation}
For $V=P\ne S$ the count follows from essentiality and the spanning just proved. For $V=S$ there are $u$ full arrows. If zero arrows occur then $P=S$, so $w=0$ and $h\le1$. Their number is then one since the proper group spans $S$. This gives row II. With no proper group, $z=0$ by \eqref{essential}. When $u>0$ the full arrows are essential and row II applies. When $u=0$ there are at most $h\le1$ zero arrows, which gives the same two alternatives. The two rows coincide for $h=w=0$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.74cm,y=.67cm,>=Latex, font=\small]
\foreach \y/\title in {3.1/I,0/II}{
 \node[left,sea,font=\bfseries] at (.48,\y){\title};
 \foreach \i in {1,...,18}{\node[gray,font=\scriptsize] at (\i,\y-.57){\i};}
}
\foreach \i in {1,2,3,4,5,10,11}{\fill[sea] (\i,3.1) circle (2.7pt);}
\foreach \i in {1,2,4,5,6,7,13}{\fill[sea] (\i,0) circle (2.7pt);}
\foreach \y/\i/\j in {3.1/7/14,3.1/8/13,3.1/9/12,3.1/15/18,3.1/16/17,0/3/8,0/10/16,0/11/15,0/12/14,0/17/18}{
 \draw[->,rust,thick] (\j,\y+.07) .. controls (\j,\y+.38+.29*\j-.29*\i) and (\i,\y+.38+.29*\j-.29*\i) .. (\i,\y+.07);
}
\foreach \y/\i in {3.1/6,0/9}{\draw[thick,black] (\i-.12,\y-.12) rectangle (\i+.12,\y+.12);}
\node[sea] at (3,3.83){$E$};
\node[sea] at (1.5,.65){$B$};
\end{tikzpicture}
\caption{At size eighteen the type $(c,h,v,w,z)=(1,1,2,1,1)$ permits two orders. The dots are positions of $W$, the square is isolated and the arcs are the arrows on $Q$. In II the first arrow has zero target image in $T$. Its source must precede the square.}
\end{figure}

\subsection{The prefixes and the invariant flags}
All nonzero arrows now have both prefixes prescribed. For a zero arrow its target prefix lies between $B$ and $AW$ and its source prefix contains $K_2$. In row II every zero source precedes a target with prefix $K_2$, so its prefix is $K_2$. Its target prefix must be $B$. In fact lift the entry from that source to its own target. The induced map on $T$ is zero, and \eqref{beta} gives $GW\subset A^2W$ since $R_I\in AW$. Thus $L_I\in K$ by the target equation, and $R_I\in B$ by the source equation, using $A K_2=B$. Genericity proves the assertion.

The isolated prefixes in row I must be $E$. They contain $K$, and the first contains preimages of $A^2W$ under $A$ by the free choice of maps $G:T\to A^2W$ on the first isolated column. They therefore contain $E$, and precede the first target. In row II the prefixes are $K_2$, immediately if there are zero arrows. In the other case the isolated prefixes lie in $K_2$ and contain $E$ as before. When $w>0$, use \eqref{beta} within the $P$ group. Its vectors form a basis of $P$ and the values $AR_I$ span $B$ modulo $A^2W$. Thus the maps on $P$ into $B/A^2W$ so obtained span the full space of such maps. Applying them to the first isolated column forces $AH_s$ to contain $B$ modulo $A^2W$. It follows that $H_s=K_2$. If $w=0$ this is already $E$.

It remains to check that the indicated prefixes allow at most one top-dimensional flag stratum per row. We give the dimension argument explicitly. Denote the full invariant flag dimension for an operator with columns $(r_j)$ by $\sum N_{r_j}$, as in \eqref{mass}. Each sequence of removals has this dimension. In row I the flag passes through $E$. Inside $E$ it must pass through $A^2W$ in a top-dimensional family. Indeed all maps $T\to A^2W$ preserve the flag and are strictly triangular, so just before the first vector outside $AW$ there is a step $D'$ with
\[
                  A^2W\subseteq D'\subseteq AW.
\]
This occurs within $E$ since $v>0$. For $\dim D'=z+l$ and $\rk A|_{D'}=k$ the choices of $D'$ have dimension $l(u-l)-(l-k)(z-k)$, by projection of the $l$-plane in $AW/A^2W$ under a rank $z$ map. The flags below and above it in $E$ have dimensions $N_{z+l-k}+N_k$ and $N_{a-l}$. Their sum with the parameter dimension falls short of $N_a+N_z$ by $lv$. The remaining flags on $W/E$ have dimension $N_u$. Hence $l=0$.

In row II the flag passes through $K_2$. The lifts within the $P$ group together with the free maps into $A^2W$ force a step between $B$ and $AW$ before the first vector of $K_2$ outside $AW$. Indeed for such a vector its image under $G$ ranges over $B$ modulo $A^2W$, by \eqref{beta} and the basis of $P$ when $w>0$. For $w=0$ the free maps suffice. If the step has dimension $u+l$, its choices have dimension $l(z-l)$ and the flags in the two pieces of $K_2$ have dimensions $N_u+N_l$ and $N_{a-l}$. The loss from $N_a+N_u$ is $l(a-z)>0$ for $l>0$. Thus the flag goes through $B$.

In particular the two rows require, respectively, the flags
\[
 0\subseteq A^2W\subseteq E\subseteq W,\qquad
 0\subseteq B\subseteq K_2\subseteq W.
\]
In each case all flags refining the indicated one form an irreducible product of ordinary flag varieties of dimension $N_a+N_u+N_z$. This follows by applying $A$ to the steps. Thus at most one sequence of removals in each row has full dimension under these requirements.

\subsection{No blocks of length three}
Here $w>0$, $c+z\le1$, and every nonzero arrow is essential by \eqref{essential}. Hence there are $h$ zero arrows. If $z=0$ then $K=B=AW$ and $K_2=W$. The zero targets have prefix $B$, the zero sources have prefix $W$ and all remaining arrows have both prefixes $W$. The flag through $B$ is forced when $h>0$. If $h=0$ then $w\le1$ and $n<8$. An isolated column, if present, cannot follow a nonzero target, by lifting the entry to that target. After a zero target its prefix must be $W$, since the equation in this column must absorb a generic element of $B$ and $G=0$ for this change. Indeed $AH_s$ is fixed independently of the generic column in $B$. Before a zero source its prefix must be $B$, by lifting the entry from that source to the isolated column and reducing modulo $AW$. This gives at most two positions, before the zero group or between the groups, and only one flag family in each.

Suppose $z=1$, so $c=0$ and $h\ge w$ by \eqref{small}. A proper nonzero group must have value $P$ since it follows the zero group and $P$ has codimension one. If it exists, the zero prefixes are $B,K_2$ exactly as for row II. The $P$ group must span $P$. To see this choose an independently generic zero target column in $B$ and write it as $Ab$ with $\pi b$ generic in $P$. Each lift from a full source to a full target satisfies $GAb=0$ by the zero target equation since $AB=0$. Since $GW\subset AW$, this forces $Gb\in B$, so $\beta(\pi b)$ lies in the image of $B$. A full target has $AR_I$ outside that image modulo $A^2W$. Thus $\pi b$ has zero coefficient at every full vector in the basis of nonzero columns. The claimed span follows by genericity. There is at most one such datum, with the flag through $B,K_2$.

If all nonzero arrows are full, their columns form a basis of $T$ and the maps $\beta$ span $\Hom(T,AW/A^2W)$. In particular $G$ on $AW$ ranges over all maps $AW/A^2W\to A^2W$, since $A$ induces an isomorphism $T\to AW/A^2W$ and maps $AW/A^2W$ onto $A^2W$. No zero target can have prefix $B$, by the argument with $Ab$ just given. Thus each has prefix $AW$ since $\dim(AW/B)=1$. Its source must have prefix $W$ by the same self-entry calculation that forced target prefix $B$ when the source prefix was $K_2$. The unrestricted maps on $AW$ force $A^2W$ as a flag step there. The flag through $A^2W,AW$ again gives at most one family of full dimension. This completes the upper bound for each type.

\subsection{Summation}
For $n\ge8$ the bound is two per type satisfying \eqref{small}, less one for each of $h=w=0$ and $v=c=z=0$. Here is the generating series calculation. For each triple $(x,y,e)$ in \eqref{small} start at
\[
 w_0=\max(0,-x),\quad z_0=\max(0,-y,\lceil(-y-e)/2\rceil),\quad
 n_0=6w_0+12z_0+4y+2x+3e .
\]
Incrementing $w$ and $z$ independently adds $6$ and $12$ to $n$. Let $A_0,B_0$ be the sums of $s^{n_0}$ for $x\ne0$ and $x=0$, respectively. The exponent lists, with repetitions, are
\[
 \begin{array}{c|l}
 A_0 & 13,4,7,5,8,11,\ 7,10,13,11,2,5\\
 B_0 & 5,8,11,9,0,3,1,4,7 .
 \end{array}
\]
The bound is the coefficient of $s^n$ in
\[
 \frac{2(A_0+B_0)}{(1-s^6)(1-s^{12})}
 -\frac{B_0}{1-s^{12}}-\frac{1+s^2+s^4}{1-s^6}
 =\sum_{j=1}^6\frac{s^j(j+(6-j)s^6)}{\gcd(j,6)(1-s^6)^2}.
\]
The equality follows by multiplication. This gives $b_n(p)\le n/\gcd(n,6)$ for $n\ge8$.

\section{All largest components and the asymptotic formula}\label{classification}
For a composition $\alpha$ of $n$, let $M_\alpha$ be the nilradical of the standard parabolic of block sizes $\alpha$. Thus a matrix in $M_\alpha$ has its nonzero entries strictly above the block diagonal. Write $C(\alpha)$ for the closure of the pairs with $X$ in the open subset of $M_\alpha$ where $Y\mapsto [X,Y]$ on $\fru_n$ has maximal rank, and $[X,Y]=0$. This is a rational variety, being the closure of a vector bundle on an open part of a linear space. Its first projection has closure $M_\alpha$.

\begin{maintheorem}\label{lim}
In every characteristic the components of largest dimension of $\cC_n$ are precisely $C(\alpha)$ for the compositions satisfying
\begin{equation}\label{blocks}
          \sum_{j}\alpha_j\alpha_{j+1}-\sum_j N_{\alpha_j}=\nu_n,
\end{equation}
together with $C(1,2,1,2,1)$ when $n=7$. They are rational and their number is $K_n$. Consequently Lim's conjecture holds, with
\[
           k_n(q)=K_n q^{\nu_n}+O_n(q^{\nu_n-1})
\]
as $q$ tends to infinity through all prime powers for each fixed $n$.
\end{maintheorem}

\begin{proof}
Put $L=\sum \alpha_j\alpha_{j+1}$. The adjacent blocks of $[X,Y]$ depend only on the diagonal blocks of $Y$. All other possible entries number $N_n-\sum N_{\alpha_j}-L$. Thus the rank is at most $N_n-L$ and
\[
         \dim C(\alpha)\ge N_n-\sum N_{\alpha_j}+L.
\]
In \eqref{blocks} this reaches the global upper bound. Distinct compositions give distinct projections.

The additional composition at seven has adjacent block sizes $1$ by $2$, $2$ by $1$, $1$ by $2$, $2$ by $1$. In the central $2$ by $2$ block two steps above the diagonal, the contribution from adjacent blocks of $Y$ has the form $a r+s b$ for a fixed column $a$ and row $b$ from $X$. Its dimension is at most three, since the column and row spaces of products overlap on $ab$ if both are nonzero. Diagonal blocks of $Y$ were already counted with their full dimension. This saves one more rank, sufficient since $L-\sum N_{\alpha_j}=6$.

For $n\le7$ enumerate the compositions in \eqref{blocks}. In order from one through seven their counts are $1,1,1,2,5,1,7$. The extra one at seven completes the bound given by \cite[Appendix A]{PS}. For $n\ge8$ it suffices to count the following family, as the previous section bounds the number by $K_n$. Take
\[
                  (l,\ 2l+r+a,\ 2l+2r+b,\ l+2r+c,\ r)
\]
where $l\ge1,\ r\ge0$ and a final zero is omitted. For this tuple the gap $n(n+6)-12(L-\sum N_{\alpha_j})$ is
\begin{equation}\label{smallQ}
                 Q=(a+b+c)^2+6(a^2+b^2+c^2)-12b(a+c).
\end{equation}
The positive definite matrix of $Q$ has inverse diagonal $(2/3,4/3,2/3)$. Thus $Q\le7$ implies $|a|,|c|\le2,\ |b|\le3$. The solutions are the zero triple and the following triples and their negatives:
\[
\begin{array}{c|l}
 a+b+c & (a,b,c)\\ \midrule
 1 &(1,0,0),(0,1,0),(0,0,1)\\
 2 &(1,1,0),(0,1,1)\\
 3 &(1,1,1)\\
 4 &(1,2,1)\\
 5 &(1,2,2),(2,2,1)\\
 7 &(2,3,2).
\end{array}
\]
For each triple of sum $s$ congruent to $n$ modulo six there are $(n-s)/6$ choices of $l$ in $1,\ldots,(n-s)/6$, with $r=(n-s)/6-l$. The three middle entries are positive for $n\ge8$, directly from the list. These compositions are distinct and satisfy \eqref{blocks}, since the gap is nonnegative and less than twelve. Summing the displayed counts in each residue class gives $n/\gcd(n,6)$. This exhausts the upper bound. The asserted asymptotic follows from Theorem~\ref{geo}. In particular this count supplies its own lower bound for the leading coefficient.
\end{proof}

For example, at size eighteen the three projections have block sizes
\[
                 (3,6,6,3),\quad(1,4,6,5,2),\quad(2,5,6,4,1).
\]
Only the adjacent positions at the proper partial sums of these compositions can be nonzero in $X$ and all of them are generically nonzero. This distinction determines how soon each family appears in the nested punctual Hilbert scheme.

\section{The ranks seen by a random commuting pair}\label{joint}
Let $\mathscr A_n$ be the list of compositions in
Theorem~\ref{lim}, including the exceptional composition at seven.
Arrange the parts of $\alpha$ in decreasing order as
$\alpha_1^*,\alpha_2^*,\ldots$, appending zeros. Write
\[
       R_\alpha(j)=n-\sum_{i=1}^j\alpha_i^*,\qquad
       S_\alpha=\{\alpha_1,\alpha_1+\alpha_2,\ldots\}\cap[1,n-1].
\]

\begin{theorem}
Choose a commuting pair $(X,Y)$ uniformly in $\cC_n(\Fq)$.
For any list of $b$ nonzero homogeneous binary forms $f_i$ of
degrees $d_i\ge1$ over $\Fq$, the joint law of the support of
the first superdiagonal of $X$ and the ranks of the $f_i(X,Y)$
is within $O_{n,b}(q^{-1})$ in total variation of the following law.
Choose $\alpha$ uniformly in $\mathscr A_n$ and return
\[
                (S_\alpha,R_\alpha(d_1),\ldots,R_\alpha(d_b)).
\]
The implied constant is independent of the forms, even if they vary
with the field.
\end{theorem}
\begin{proof}
Over the algebraic closure, $\mathrm{GL}_2$ acts by linear changes
of the pair. It preserves every irreducible component since it is
connected. In particular both matrices on $C(\alpha)$ belong to
$M_\alpha$. Every linear combination lowers the block flag by one.
A product of $j$ such maps has rank at most $R_\alpha(j)$.
Indeed choose the $j$ largest blocks in their original order.
At the rightmost selected block restrict the domain of the first
map to the flag step ending there, charging the dimension above it
to the rank. Its image is below that block. Repeat with the next
selected block to the left. The charged dimensions and the final
image dimension sum to at most the total size of the unselected
blocks. Products of length at least the flag length are zero.
Factor a binary form over the algebraic closure to obtain this bound.

The bound is attained for powers of a single matrix. Number basis
vectors within each block and link consecutive occurrences of each
number from right to left. The resulting chains have lengths
$\#\{i:\alpha_i\ge h\}$ for $h=1,\ldots,\max_i\alpha_i$.
Their powers have exactly the asserted ranks. The pairs $(X,cX)$
belong to $C(\alpha)$ for every $X\in M_\alpha$, by closing up
from the open set of maximal commutator rank. Choose $c$ outside
the finite zero sets of the $f_i(1,c)$ to see that the rank bounds
are simultaneously attained. Nonvanishing of the listed adjacent
entries is also a dense open condition.

Each component has $q^{N_n+\nu_n}+O_n(q^{N_n+\nu_n-1})$ points
by the open vector bundle description. Intersections, smaller
components and failure of a dense open condition cost one power of
$q$. The estimate is uniform since one need only test minors for
$d_i<n$. Their degrees are bounded in terms of $n$, and the ambient
commuting equations have fixed degree. Equivalently, eliminate the
linear equations on each maximal-minor chart and apply the polynomial
zero bound on its free parameters. Dividing by the count of all
pairs proves the claim.
\end{proof}

\begin{corollary}
For a uniformly chosen conjugacy class of $U_n(q)$ the Jordan
partition of the unipotent element has, up to $O_n(q^{-1})$ in total
variation, the distribution of the transpose of $\alpha^*$ for
uniform $\alpha\in\mathscr A_n$.
\end{corollary}
\begin{proof}
The number of $Y$ above $X$ is the order of the centralizer of
$1+X$ in $U_n(q)$. Each conjugacy class therefore receives equal
mass. Use the forms $X^j$ for $1\le j\le n$.
\end{proof}

\end{document}